\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[round,authoryear]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\hypersetup{pdftitle={Gaussian Hessian measures and sharp bounds for weighted polyhedral skeleta},pdfauthor={Sen Zhang},pdfsubject={Convex geometry and Gaussian probability}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\Wi}{\mathcal{W}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\prox}{\operatorname{prox}}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\MA}{\operatorname{MA}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\doiurl}[1]{\url{https://doi.org/#1}}
\setcitestyle{authoryear,round,aysep={,},citesep={,}}

\title[Gaussian Hessian measures and weighted skeleta]{Gaussian Hessian measures and sharp bounds\\ for weighted polyhedral skeleta}
\author{Sen Zhang}
\address{Department of Public Basic Courses, Nanjing University of Industry Technology, Nanjing, Jiangsu 210023, China}
\email{szhang@niit.edu.cn}
\date{23 December 2026}
\thanks{This work was supported by the Jiangsu Provincial Department of Education through the General Program of Natural Science Research for Higher Education Institutions of Jiangsu Province (Basic Science) (grant no.~25KJD110002).}

\begin{document}

\begin{abstract}
We bound the Gaussian mass of the faces of a polyhedron defined by
$p$ inequalities with distinct unit normals. Each face of codimension $k$
receives weight $k!$ times the $k$-dimensional volume of the convex hull
of zero and its active normals. If $K$ is the convex hull of zero and all
the normals, the weighted sum is at most $k!V_k(K)/(2\pi)^{k/2}$, where
$V_k$ is the $k$th intrinsic volume. The bound allows nonsimple faces.
For $1\le k\le\dim K$, equality holds precisely when $k=\dim K$ and
every threshold is zero. For fixed $k$, cubes attain the order
$(\log p)^{k/2}$ as $p$ grows. The proof uses a Gaussian comparison for
Hessian measures of finite convex functions with prescribed bounds
on their subgradients. The normalized average increases weakly with
scale. It converges at small scales to the intrinsic volume of the
subdifferential at the centre and at large scales to that of the closed
convex hull of all subgradients. A deficit at one point gives an explicit
lower bound on the loss in the Gaussian comparison. Consequently,
equality at a single positive scale characterizes the centred support
function up to an additive constant for $1\le k\le\dim K$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

How much Gaussian mass can the faces of a polyhedron carry?
For facets, Nazarov's estimate grows as the square root of the logarithm of
the number of defining halfspaces. Already for vertices of a regular polygon
the unweighted sum of the Gaussian densities can grow linearly with the
number of sides. Weighting each vertex by the sine of the angle between
its two outward normals changes the answer. In higher codimension the
corresponding weight is a volume formed from the active normals.

We give a bound that retains the entire convex hull of the normals
and zero. We also determine which systems attain it. The proof separates
two potential sources of loss. The convex function measuring constraint
violation may fail to be a support function, or some of its Hessian
measure may lie outside the polyhedron. A quantitative estimate for the
first loss and a rank argument for the second yield the equality cases.

\subsection{Notation and Hessian measures}
Let $d\ge1$ and let $G$ be standard Gaussian in $\R^d$. Write
$\varphi_\sigma(x)=(2\pi\sigma^2)^{-d/2}e^{-\abs{x}^2/(2\sigma^2)}$
for $\sigma>0$, with $\varphi=\varphi_1$. We use $\kappa_j$ for the
volume of the unit ball in $\R^j$ and $\kappa_0=1$. For a nonempty
compact convex set $K\subseteq\R^d$, let $h_K(x)=\max_{z\in K}\langle z,x\rangle$.
We normalize the intrinsic volumes $V_j$ and Gaussian mean width $w$ by
\begin{equation}\label{eq:width}
 \vol_d(K+rB^d)=\sum_{j=0}^d\kappa_{d-j}r^{d-j}V_j(K),\qquad
 w(K)=\E h_K(G)=V_1(K)/\sqrt{2\pi}.
\end{equation}
Here $r\ge0$ and $B^d$ is the Euclidean unit ball. In particular $V_0=1$
and $V_d=\vol_d$. Dimensions of convex sets are affine dimensions. We use the one-sided convention for width and
verify the identity for $V_1$ in Section~\ref{sec:prox}.

For a finite convex function $f:\R^d\to\R$, the local Steiner formula
\citep{CH00,CH05} defines nonnegative Radon measures
$\Psi_j(f,\cdot)$ by
\begin{equation}\label{eq:steiner-measure}
 \Phi_\lambda(f,A):=\vol_d\{x+\lambda z:x\in A,\ z\in\partial f(x)\}
 =\sum_{j=0}^d\lambda^j\Psi_j(f,A)
\end{equation}
for bounded Borel sets $A$ and $\lambda>0$. Thus $\Psi_j$ is the coefficient of
$\lambda^j$ itself. Here $\Psi_0$ is Lebesgue
measure and $\Psi_d$ is the Monge--Amp\`ere measure. On a region where
$f$ is $C^2$, $\Psi_j(f,dx)=e_j(D^2f(x))\,dx$, with $e_j$ the elementary
symmetric polynomial of degree $j$ in the eigenvalues. Indeed,
$x\mapsto x+\lambda\nabla f(x)$ is injective there by monotonicity of
the subgradient, and its Jacobian is $\det(I+\lambda D^2f(x))$.

\begin{theorem}[Gaussian coefficient bounds]\label{thm:moments}
Let $f:\R^d\to\R$ be convex with $\partial f(x)\subseteq K$ for all $x$.
For every $x_0\in\R^d$, $\sigma>0$ and $0\le k\le d$,
\begin{equation}\label{eq:moments}
 \int_{\R^d}\varphi_\sigma(x-x_0)\,\Psi_k(f,dx)
 \ \le\ \frac{V_k(K)}{(2\pi)^{k/2}\sigma^k}
 \ \le\ \frac{1}{k!}\left(\frac{w(K)}{\sigma}\right)^k .
\end{equation}
For every $K,x_0$ and $c\in\R$, the function $f=h_K(\cdot-x_0)+c$
is admissible and attains the intrinsic-volume bound simultaneously
for all $k$ and $\sigma$.
For fixed $x_0$ and $k$, put
\[
 B_k(\sigma)=(\sqrt{2\pi}\,\sigma)^k
     \int_{\R^d}\varphi_\sigma(x-x_0)\,\Psi_k(f,dx).
\]
Then $B_k$ is nondecreasing on $(0,\infty)$ with
\[
 \lim_{\sigma\downarrow0} B_k(\sigma)=V_k(\partial f(x_0)),\qquad
 \lim_{\sigma\to\infty} B_k(\sigma)=V_k(K_f),
\]
where $K_f$ is the closed convex hull of $\partial f(\R^d)$.
For $1\le k\le\dim K$, we have $B_k(\sigma)=V_k(K)$ at some
$\sigma>0$ if and only if
\[
 f(x_0+y)-f(x_0)=h_K(y)\quad\text{for every }y\in\R^d.
\]
For $k>\dim K$ both $B_k(\sigma)$ and $V_k(K)$ vanish, and for $k=0$
both equal one.

If $f\in C^2$ and $V$ is any random vector in $\R^d$
independent of $G$, then
\begin{equation}\label{eq:moments-smooth}
 \E e_k(D^2 f(V+\sigma G))
 \le \frac{V_k(K)}{(2\pi)^{k/2}\sigma^k}
 \le \frac{1}{k!}\left(\frac{w(K)}{\sigma}\right)^k .
\end{equation}
The integral and expectation are finite. For each fixed $k\ge1$, the least constant
$C$ in the direct bound by $C(w(K)/\sigma)^k$, uniform over $d\ge k$
and all admissible data, is $1/k!$ in each of
\eqref{eq:moments} and \eqref{eq:moments-smooth}.
\end{theorem}

\subsection{Polyhedral skeleta}
Fix $p\ge1$, distinct unit vectors $u_1,\dots,u_p$ and thresholds
$b_1,\dots,b_p\in\R$. Set
\[
 P=\{x:\langle u_i,x\rangle\le b_i,\ i\le p\},\qquad
 K_P=\conv\{0,u_1,\dots,u_p\},\qquad M_+=h_{K_P}(G).
\]
Thus $M_+=\max\{0,\max_i\langle u_i,G\rangle\}$. The set $P$ may be
unbounded, empty or lower-dimensional. For $J\subseteq[p]$, let
\[
 F_J=\{x\in P:\{i:\langle u_i,x\rangle=b_i\}=J\}.
\]
Write $N_J=\spn\{u_i:i\in J\}$, $r_J=\dim N_J$ and
$\Sigma_J=\conv(\{0\}\cup\{u_i:i\in J\})$. Each nonempty $F_J$ is
relatively open in a translate of $N_J^\perp$. For $1\le k\le d$ define
\begin{equation}\label{eq:sk-def}
 S_k(P)=\sum_{\substack{F_J\ne\emptyset\\ r_J=k}}
 k!\,\vol_k(\Sigma_J)\int_{F_J}\varphi\,d\cH^{d-k}.
\end{equation}
Volumes on subspaces and Hausdorff measures on affine planes have
the Euclidean normalization, with counting measure in dimension zero.
Each face integral is finite. Indeed, a $(d-k)$-plane at distance $a$
from zero has Gaussian integral $(2\pi)^{-k/2}e^{-a^2/2}$ by orthogonal
coordinates. For nonsimple faces the weights may depend on the
chosen system of inequalities. In general position, meaning $r_J=\abs J$ whenever
$F_J\ne\emptyset$, the weights in \eqref{eq:sk-def} are
\begin{equation}\label{eq:gram}
 k!\,\vol_k(\Sigma_J)=\sqrt{\Delta_J},\qquad
 \Delta_J=\det(\langle u_i,u_j\rangle)_{i,j\in J}.
\end{equation}
Indeed, the Gram determinant is the squared volume of the
parallelepiped spanned by the $k$ normals. General position holds for
Lebesgue-almost every $b$, since any dependent system of active
equalities constrains its right-hand side to a proper linear subspace.

\begin{theorem}[Weighted skeleta]\label{thm:skeleta}
For the system above, in every codimension $1\le k\le d$,
\begin{equation}\label{eq:skeleta-bounds}
 S_k(P)\le \frac{k!\, V_k(K_P)}{(2\pi)^{k/2}}
 \le (\E M_+)^k\le (2\log(p+1))^{k/2}.
\end{equation}
Let $r=\dim K_P$. For $1\le k\le r$,
\[
 S_k(P)=\frac{k!\,V_k(K_P)}{(2\pi)^{k/2}}
 \quad\Longleftrightarrow\quad
 k=r\ \text{ and }\ b_1=\cdots=b_p=0 .
\]
For $r<k\le d$, both $S_k(P)$ and $V_k(K_P)$ vanish.
For each $1\le k\le d$ a system with $p=k$ attains the intrinsic-volume
bound. For fixed $k$, cubes attain the order $(\log p)^{k/2}$ as $p$ grows.
If $P$ has nonempty interior, $S_1(P)$ equals its Gaussian surface
area $\int_{\partial P}\varphi\,d\cH^{d-1}$.
\end{theorem}

The width bound in \eqref{eq:skeleta-bounds} follows from
$k!V_k(K_P)\le V_1(K_P)^k$ \citep{Chevet,McMullen} and
$V_1(K_P)=\sqrt{2\pi}\,\E M_+$. Jensen's inequality and the Gaussian
moment generating function give the logarithmic bound. The
intrinsic-volume bound is sharp in the sense that in every codimension
some system attains it. For prescribed normals and $k<r$, no choice of
thresholds gives equality.

\subsection{Relation to prior work}\label{sec:related}

The starting point for Theorem~\ref{thm:moments} is the functional
Cauchy--Kubota formula of \citet[Theorem~4.6]{CLM-II}.
The formula reduces a radial integral to Monge--Amp\`ere integrals
on linear sections. The same authors evaluate support functions
\citep[Proposition~5.3]{CLM-II}. Their mixed Monge--Amp\`ere representation
and their formula for the mass at the origin
\citep[Theorems~2.5 and~4.5(c)]{CLM-III} already contain the ingredients
of the small-scale limit. See also \citet[Theorem~1.4 and Lemma~5.3]{HMU}
for mixed measures and subgradients of restrictions.
For an earlier monotonicity formula in the setting of real supercurrents,
see \citet[Proposition~3.4]{Lagerberg}.

In codimension one, Nazarov's Gaussian surface area bound for polyhedra
is $\sqrt{2\log p}+2$ \citep[Theorem~20, full version]{KOS}.
See \citet{Nazarov} for the extremal problem over convex sets.
Chernozhukov, Chetverikov, Kato and Koike
(2026, \href{https://arxiv.org/abs/2611.21474v2}{arXiv:2611.21474v2},
Lemma~1, (15)) bound Gaussian rectangle layers by an expected maximum.
Corollary~\ref{cor:density} recovers the polyhedral layer bound of
Chernozhukov and Koike
(2026, \href{https://arxiv.org/abs/2612.24214v1}{arXiv:2612.24214v1},
Theorem~1). Section~\ref{sec:angle} compares earlier angle weights
for ridges with the volume weight in \eqref{eq:sk-def}.

We apply the functional Cauchy--Kubota formula to obtain a sharp Gaussian
comparison for each Hessian measure and identify its limits at small and
large scales.
A gap from the centred support function at one point forces a quantitative
deficit at every positive scale (Proposition~\ref{prop:deficit}).
For polyhedra, the face mass formula in Lemma~\ref{lem:faces} turns
this comparison into a sharp intrinsic-volume bound in every codimension,
with the volume weight $k!\vol_k(\Sigma_J)$ even on nonsimple faces.
Combining the deficit estimate with an analysis of the mass outside $P$
gives the equality classification in Theorem~\ref{thm:skeleta} for
arbitrary thresholds.

\section{The radial comparison}\label{sec:radial}

We use the following form of the functional Cauchy--Kubota formula.
Let $1\le k<d$, put $m=d-k$, and write $dE$ for invariant probability
measure on the Grassmannian $G(d,k)$. Equivalently, rotate a fixed
$k$-plane by a Haar-distributed orthogonal transformation. Define
\[
 C_{d,k}=\binom dk\frac{\kappa_d}{\kappa_k\kappa_m},\qquad
 A_m\zeta(s)=\kappa_m\left(s^m\zeta(s)+m\int_s^\infty t^{m-1}\zeta(t)\,dt\right).
\]
For a continuous, compactly supported real function $\zeta$ on $[0,\infty)$
and any finite convex $v$ on $\R^d$,
\begin{equation}\label{eq:ck}
 \int \zeta(\abs x)\,\Psi_k(v,dx)=
 C_{d,k}\int_{G(d,k)}\int_E A_m\zeta(\abs y)\,
                  \MA_E(v|_E,dy)\,dE .
\end{equation}
Here $\MA_E(g,D)=\vol_k(\partial_E g(D))$ is the Alexandrov
Monge--Amp\`ere measure in $E$, using the union of subgradients over $D$.

Equation~\eqref{eq:ck} is the formula of \citet[Theorem~4.6]{CLM-II} in the
normalization of \eqref{eq:steiner-measure}. The restriction of $\zeta$
to $(0,\infty)$ belongs to the class $D_k^d$ of that paper.
Its functional $\mathrm V_{k,\zeta}^{d,*}$ agrees with the left side
for smooth functions with positive definite Hessian by
\citet[Theorem~4.1]{CLM-II}. To pass to a finite convex $v$, convolve with
smooth compactly supported mollifiers and add a positive multiple of
$\abs x^2$ tending to zero. This gives local uniform convergence and
hence epi-convergence. The functional is continuous, and the Hessian
measures on the subgradient graph converge weakly
\citep[Theorems~7.1 and~7.3]{CLM-H}. Over a fixed compact set the
approximants have uniformly bounded subgradients, by the difference
quotient bounds on a larger ball. We may therefore insert a common compact
cutoff in the slope variable when testing the graph measures. In the
notation of \citet[(7.1)]{CLM-H} the exact conversion is
$\Psi_k(v,A)=\binom dk\Theta_{d-k}(v,A\times\R^d)$.
This proves the identification.

\begin{lemma}[Comparison for radial weights]\label{lem:radial}
Let $v$ be finite and convex on $\R^d$ with $\partial v(\R^d)\subseteq K$. For $0\le k\le d$ and continuous,
compactly supported, nonnegative, nonincreasing $\zeta$ on $[0,\infty)$,
\begin{equation}\label{eq:radial}
 \int \zeta(\abs x)\,\Psi_k(v,dx)
 \le V_k(K)\int_{\R^{d-k}}\zeta(\abs y)\,dy
 =\int \zeta(\abs x)\,\Psi_k(h_K,dx).
\end{equation}
The integral over $\R^0$ means evaluation at zero.
\end{lemma}

\begin{proof}
The endpoints are immediate from $\Psi_0(v,dx)=dx$ and
$\Psi_d(v,\R^d)=\vol_d(\partial v(\R^d))\le\vol_d(K)$. For $h_K$ the
subgradient at zero already equals $K$.

Let $1\le k<d$. For $s\ge0$, polar coordinates give
\begin{equation}\label{eq:transform}
 A_m\zeta(s)=\int_{\R^m}\zeta(\max\{s,\abs y\})\,dy
 \le \int_{\R^m}\zeta(\abs y)\,dy=A_m\zeta(0).
\end{equation}
Let $\pi_E$ denote orthogonal projection onto $E$. We use the exact restriction identity
\[
 \partial_E(v|_E)(y)=\pi_E\partial v(y) \qquad (y\in E)
\]
from \citet[Lemma~5.3, (5.1)]{HMU}. Restricting a support gives one
inclusion. Conversely, separate the graph of an affine support on $E$
from the open strict epigraph of $v$. The separating functional has
nonzero vertical coefficient, as is seen by moving vertically above
the contact point. Normalization yields an affine support of $v$
whose slope projects to the prescribed slope on $E$. Thus every
section slope belongs to $\pi_E K$.
The inner integral in \eqref{eq:ck}
is therefore at most $A_m\zeta(0)\vol_k(\pi_E K)$. For $v=h_K$ we have
$v|_E=h_{\pi_EK}$ and the entire mass $\vol_k(\pi_E K)$ is carried by
the origin. This gives equality on every subspace. Integrating and using
the classical Kubota formula \citep{Schneider},
\[
 C_{d,k}\int_{G(d,k)}\vol_k(\pi_EK)\,dE=V_k(K),
\]
proves the assertion. This support-function identity is also given by
\citet[Proposition~5.3]{CLM-II}.
\end{proof}

\subsection{Scale and the deficit at one point}\label{sec:scale}

Fix $x_0$ and put $v(y)=f(x_0+y)-f(x_0)$ and $D=\partial f(x_0)$.
The set $D$ is nonempty, compact and convex. Write $m=d-k$. For $s\ge0$
define
\begin{equation}\label{eq:kernel}
 W_m(s)=(2\pi)^{-m/2}\int_{\R^m}
  \exp\!\left(-\tfrac12\max\{s,\abs z\}^2\right)\,dz .
\end{equation}
In particular $W_0(s)=e^{-s^2/2}$. The kernel is strictly decreasing
from one to zero. For $0\le a<b$ the integrands differ strictly on
$\{\abs z<b\}$, and the limit follows by Gaussian domination.

For $1\le k<d$, write $\mu_E=\MA_E(v|_E,\cdot)$. We have
\begin{equation}\label{eq:scaled}
 B_k(\sigma)=C_{d,k}\int_{G(d,k)}\int_E
       W_m(\abs y/\sigma)\,\mu_E(dy)\,dE .
\end{equation}
Indeed, translation in \eqref{eq:steiner-measure} reduces the calculation
to $v$ at zero. Use \eqref{eq:ck} with the increasing cutoffs
\[
 \zeta_n(t)=(2\pi\sigma^2)^{-d/2}e^{-t^2/(2\sigma^2)}
                  \min\{1,(n+1-t)_+\}.
\]
Apply monotone convergence in \eqref{eq:transform} and on both sides
of \eqref{eq:ck}. Scaling the complementary variable by $\sigma$
gives \eqref{eq:scaled}. For $k=d$ the formula reads
$B_d(\sigma)=\int W_0(\abs{x-x_0}/\sigma)\,\Psi_d(f,dx)$.

The restriction identity used in Lemma~\ref{lem:radial} gives
\begin{equation}\label{eq:atom}
 \mu_E(E)\le\vol_k(\pi_EK),\qquad
 \mu_E(\{0\})=\vol_k(\pi_E D).
\end{equation}
Thus \eqref{eq:scaled} is finite. It gives monotonicity in $\sigma$,
and dominated convergence first on each plane and then over the
Grassmannian gives the small-scale limit by Kubota. For $k=d$ use
$\Psi_d(f,\{x_0\})=\vol_d D$ and $\Psi_d(f,\R^d)\le\vol_d K$.
For $k=0$ the Gaussian integrates to one.

For the large-scale limit put $g_\sigma(y)=(f(x_0+\sigma y)-f(x_0))/\sigma$.
Then $g_\sigma$ is convex with
$\partial g_\sigma(y)=\partial f(x_0+\sigma y)\subseteq K_f$.
Scaling in \eqref{eq:steiner-measure} gives
$\Psi_k(g_\sigma,A)=\sigma^{k-d}\,\Psi_k(f,x_0+\sigma A)$, and hence
\begin{equation}\label{eq:blowdown}
 B_k(\sigma)=(2\pi)^{k/2}\int_{\R^d}\varphi\,d\Psi_k(g_\sigma).
\end{equation}
By convexity $g_\sigma$ is nondecreasing in $\sigma$. A subgradient of $f$
at $x_0+\sigma y$ shows that $g_\sigma\le h_{K_f}$. If $z\in\partial f(q)$, then
\[
 g_\sigma(y)\ge\langle z,y\rangle
    +\sigma^{-1}\bigl(f(q)-f(x_0)+\langle z,x_0-q\rangle\bigr).
\]
Letting $\sigma\to\infty$ and taking the supremum over all such $z$ gives
$g_\sigma\uparrow h_{K_f}$ pointwise. By Dini's theorem the convergence is locally
uniform. Since all subgradients lie in the compact set $K_f$, the measures
$\Psi_k(g_\sigma,\cdot)$ converge to $\Psi_k(h_{K_f},\cdot)$ on continuous
functions with compact support \citep[Theorems~7.1 and~7.3]{CLM-H}.
Test with increasing cutoffs of $\varphi$. Lemma~\ref{lem:radial} and
monotone convergence give
$\liminf_{\sigma\to\infty}B_k(\sigma)\ge V_k(K_f)$. The reverse inequality
$B_k(\sigma)\le V_k(K_f)$ follows from \eqref{eq:scaled} and
\eqref{eq:atom} with $K_f$ in place of $K$, and directly for $k=d$.

We will use the fact that $V_k(L)<V_k(K)$ whenever $L\subsetneq K$
is nonempty, compact and convex and $1\le k\le\dim K$. Take
$x\in K\setminus L$ and let $z$ be its nearest point in $L$.
For $e=x-z$ the nearest point condition gives
$\langle e,\ell-z\rangle\le0$ for all $\ell\in L$, whereas
$\langle e,x-z\rangle=\abs e^2>0$.
Choose a $k$-plane $E\subseteq\spn(K-K)$ containing $e$.
Then $\pi_E K$ has interior in $E$, so some
$k$-simplex $T\subseteq K$ has full-dimensional projection.
Shrinking $T$ sufficiently towards $x$ keeps it in $K$ and makes
$\langle e,t-z\rangle>0$ for every $t\in T$. Since $e\in E$,
$\pi_E T$ is disjoint from $\pi_E L$ and still has positive volume.
Under small rotations of $E$ the projected sets remain disjoint by
compactness, and the projected vertices remain affinely independent.
Thus the projected volumes of $K$ and $L$ differ strictly on a nonempty
open set of planes. Finitely many rotations of this set cover the compact
Grassmannian, so it has positive invariant measure. Kubota gives the claim.
For $k=d$ the simplex itself suffices. For $k>\dim K$ all projections
have zero $k$-volume, so $V_k(K)=0$.

\begin{proposition}[One-point deficit]\label{prop:deficit}
Under the assumptions of Theorem~\ref{thm:moments}, let
$1\le k\le\dim K$. Suppose that $\delta=h_K(y)-v(y)>0$ for some
$y\in\R^d$. Put
\[
 \rho=\frac{\delta}{2\diam K},\qquad
 L=K\cap\{z:\langle z,y\rangle\le h_K(y)-\delta/2\}.
\]
Then, for every $\sigma>0$,
\begin{equation}\label{eq:deficit}
 V_k(K)-B_k(\sigma)\ge
 [1-W_{d-k}(\rho/\sigma)] [V_k(K)-V_k(L)]>0 .
\end{equation}
\end{proposition}

\begin{proof}
Fix $a\in D$ and $z\in\partial f(x_0+t)$. The inequalities
$v(t)\ge\langle a,t\rangle$ and
$v(y)\ge v(t)+\langle z,y-t\rangle$ give
\[
 \langle z,y\rangle\le v(y)+\langle z-a,t\rangle
              \le h_K(y)-\delta+(\diam K)\abs t .
\]
For $\abs t\le\rho$ we have $(\diam K)\abs t\le\delta/2$, so every
such slope lies in $L$. Taking $t=0$ gives $D\subseteq L$, while
every maximizer of $\langle\cdot,y\rangle$ on $K$ is excluded.
Hence $L$ is nonempty, compact and convex with $V_k(L)<V_k(K)$.

For $k<d$ the restriction identity now gives
$\mu_E(E\cap\overline B(0,\rho))\le\vol_k(\pi_E L)$ on each $k$-plane.
With $\alpha=W_m(\rho/\sigma)$, we have
$W_m(\abs u/\sigma)\le \alpha+(1-\alpha)\mathbf 1_{\{\abs u\le\rho\}}$
for the integration variable $u$ on $E$. By \eqref{eq:atom}, the inner integral is at most
\[
 \alpha\vol_k(\pi_E K)+(1-\alpha)\vol_k(\pi_E L).
\]
Integrating in \eqref{eq:scaled} and applying Kubota gives
$B_k(\sigma)\le \alpha V_k(K)+(1-\alpha)V_k(L)$. For $k=d$ the same bound
follows by splitting $\Psi_d(f,\cdot)$ over $\overline B(x_0,\rho)$
and its complement. Rearranging gives \eqref{eq:deficit}, with
strict positivity since $\rho>0$ and $\alpha<1$.
\end{proof}

\subsection{The coefficient bounds and their sharpness}

\begin{proof}[Proof of Theorem~\ref{thm:moments}]
The bound $B_k(\sigma)\le V_k(K)$ follows from \eqref{eq:scaled} and \eqref{eq:atom},
or directly in orders zero and $d$. The scale assertions were proved
above. If $k>\dim K$ the bound forces $B_k(\sigma)=0$.
A support at $x_0+y$ gives $v(y)\le h_K(y)$.
For $1\le k\le\dim K$, Proposition~\ref{prop:deficit} precludes a
strict inequality at any $y$ when equality holds at one positive scale.
Conversely, $v=h_K$ gives equality by Lemma~\ref{lem:radial} and
monotone convergence. Adding a constant preserves the subgradients.

By the Chevet--McMullen inequality \citep{Chevet,McMullen}
(see also \citealp[(2.18)]{Mourtada}),
$V_j^2\ge(1+1/j)V_{j-1}V_{j+1}$ for $1\le j<d$, where $V_j=V_j(K)$.
Multiplying by $(j!)^2$ gives $a_j^2\ge a_{j-1}a_{j+1}$ for
$a_j=j!V_j$. For $1\le j\le\dim K$ the terms are positive by strict
monotonicity applied to a singleton. Thus the successive ratios
$a_j/a_{j-1}$ are nonincreasing and each is at most $a_1/a_0=V_1$.
Their product up to $k$ is $a_k$ since $a_0=1$. This gives
\begin{equation}\label{eq:mcmullen}
 k!V_k(K)\le V_1(K)^k .
\end{equation}
For $k>\dim K$ the left side vanishes, and for $k=0$ both sides are one.
Dividing by $k!(\sqrt{2\pi}\,\sigma)^k$ and using \eqref{eq:width}
gives the width bound in \eqref{eq:moments}.
For $C^2$ functions use the density of $\Psi_k$ and integrate over the
law of $V$. Independence gives a product law. Tonelli applies since the
Hessian is positive semidefinite, and the finite bound independent of
the centre proves integrability without a moment assumption on $V$. Proposition~\ref{prop:ball} below proves optimality.
\end{proof}

\begin{proposition}[Balls]\label{prop:ball}
For $f(x)=\abs x=h_{B^d}(x)$ and fixed $1\le k<d$,
\[
 \int\varphi\,d\Psi_k(f)=
 \binom{d-1}k\frac{\Gamma((d-k)/2)}{2^{k/2}\Gamma(d/2)},\qquad
 \lim_{d\to\infty}\frac{k!\int\varphi\,d\Psi_k(f)}{w(B^d)^k}=1.
\]
\end{proposition}

\begin{proof}
Off zero, $D^2f(x)=\abs{x}^{-1}(I-xx^\top/\abs{x}^2)$, so
$e_k(D^2f(x))=\binom{d-1}k\abs{x}^{-k}$. At zero,
$\Phi_\lambda(f,\{0\})=\lambda^d\kappa_d$, so $\Psi_k(f,\{0\})=0$ for
$k<d$. Integrating in polar coordinates gives the formula. As $d$ tends
to infinity with $k$ fixed, $\E\abs G^{-k}\sim d^{-k/2}$ and
$w(B^d)=\E\abs G\sim\sqrt d$, by the gamma ratio asymptotics.
The same sharpness holds in the smooth class by taking
$f_\varepsilon(x)=\sqrt{\abs x^2+\varepsilon^2}$. Its gradients lie in
$B^d$, and the nonnegative densities converge off zero. Fatou's lemma
gives the required lower bound as $\varepsilon\downarrow0$. Indeed,
a uniform smooth bound with constant $C$ applied with $V=0$, $\sigma=1$
first gives $\int\varphi\,d\Psi_k(f)\le Cw(B^d)^k$ for each $d>k$.
The limit in $d$ then forces $C\ge1/k!$ in both classes.
\end{proof}

\section{From Hessian measures to faces}\label{sec:poly}

Consider the nonnegative convex function
\[
 f_P(x)=\max\{0,\max_{1\le i\le p}(\langle u_i,x\rangle-b_i)\}.
\]
The subdifferential of a finite maximum of affine functions is the
convex hull of the active slopes. Indeed, each such convex combination
is a subgradient. Conversely, the directional derivative in any
direction is the maximum of the active slopes in that direction, since
the finitely many inactive terms have strictly positive gaps. Separation
gives the reverse inclusion. Thus $\partial f_P(x)\subseteq K_P$
everywhere, with $\partial f_P(x)=\Sigma_J$ for $x\in F_J$.

\begin{lemma}[Face mass]\label{lem:faces}
If $F_J\ne\emptyset$ and $r_J=k$, then for every Borel set $A\subseteq F_J$,
\[
 \Psi_k(f_P,A)=\vol_k(\Sigma_J)\,\cH^{d-k}(A),\qquad
 \Psi_j(f_P,A)=0\quad(j\ne k).
\]
\end{lemma}

\begin{proof}
First take $A$ bounded and fix $a\in F_J$. We have $A-a\subseteq N_J^\perp$
and $\Sigma_J\subseteq N_J$. Translation by $-a$ identifies
$A+\lambda\Sigma_J$ with the orthogonal product of $A-a$ and
$\lambda\Sigma_J$. Consequently
\[
 \Phi_\lambda(f_P,A)=\vol_d(A+\lambda\Sigma_J)
 =\lambda^k\vol_k(\Sigma_J)\,\cH^{d-k}(A).
\]
Comparing coefficients in the identity \eqref{eq:steiner-measure}
gives the formula and shows that $\Psi_j(f_P,A)=0$ for $j\ne k$.
Increasing bounded sets exhaust any $A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:skeleta}]
The sets $F_J$ are pairwise disjoint. Lemma~\ref{lem:faces} therefore gives
\[
 \frac{S_k(P)}{k!}
 =\int_P\varphi\,d\Psi_k(f_P)
 \le\int_{\R^d}\varphi\,d\Psi_k(f_P).
\]
Applying Theorem~\ref{thm:moments} with $x_0=0$, $\sigma=1$ and $K=K_P$
and multiplying by $k!$ gives the intrinsic-volume and width bounds,
since $w(K_P)=\E M_+$.
For $t>0$, Jensen's inequality and the Gaussian moment generating
function give
\[
 \exp(t\E M_+)\le\E e^{t M_+}
 \le 1+\sum_{i=1}^p\E e^{t\langle u_i,G\rangle}
 \le(p+1)e^{t^2/2}.
\]
Taking logarithms gives $\E M_+\le t/2+\log(p+1)/t$.
Set $t=\sqrt{2\log(p+1)}$. More generally, the same argument gives
$w(K)\le\sqrt{2\log m}$ if $K\subseteq\conv\{v_1,\dots,v_m\}$ and
$\abs{v_i}\le1$, with $w(K)=0$ for $m=1$.

Write $U=\spn\{u_i:1\le i\le p\}$, so $\dim U=r$. If $k>r$,
there is no stratum of rank $k$ and $V_k(K_P)=0$. Suppose henceforth
that $1\le k\le r$.

\emph{Necessity.} Strict inclusion applied to a singleton in $K_P$
gives $V_k(K_P)>0$. Equality in the intrinsic-volume bound implies $S_k(P)>0$,
so $P$ is nonempty. It also forces equality in the full-space
bound for $f_P$ and, since $\varphi>0$, gives
$\Psi_k(f_P,\R^d\setminus P)=0$. Theorem~\ref{thm:moments} yields
$f_P=h_{K_P}+c$. Both functions $f_P$ and $h_{K_P}$ have minimum zero,
so $c=0$. Evaluating at zero gives $b_i\ge0$ for all $i$.
Now $f_P(u_i)=h_{K_P}(u_i)=1$. Since $\langle u_j,u_i\rangle<1$
for $j\ne i$, only the term $1-b_i$ can attain this value. Thus $b_i=0$.

Assume $k<r$. Choose a point $a$ satisfying
$\langle u_i,a\rangle\le1$ for all $i$, with as many equalities as
possible. Such a point exists since zero is feasible and the possible
counts form a finite set. The tight normals span $U$. Otherwise,
choose a direction orthogonal to them with positive pairing with
some other normal. Move along that direction until the first new
constraint becomes tight, contradicting maximality. It follows that
$f_P(a)=1$, so $a\notin P$. The convex hull $D_a$ of the tight normals
is contained in $\partial f_P(a)$ and has affine dimension at least
$r-1\ge k$, since its linear span has dimension $r$.

Choose $s>0$ such that $\overline B(a,s)\cap P=\emptyset$.
Apply \eqref{eq:ck} at centre $a$ with $\zeta(t)=(s-t)_+$.
Retaining only the atoms at zero in the sections and using
\eqref{eq:atom} and Kubota gives a lower bound
$A_{d-k}\zeta(0)V_k(D_a)>0$ for the integral.
This contradicts the vanishing of the exterior mass. Thus $k=r$.

\emph{Sufficiency.} Let $k=r$ and $b_i=0$ for every $i$. For $J=[p]$ we
have $F_J=U^\perp$, $r_J=r$ and $\Sigma_J=K_P$. This stratum contributes
\[
 r!\,\vol_r(K_P)\int_{U^\perp}\varphi\,d\cH^{d-r}
 =\frac{r!\,V_r(K_P)}{(2\pi)^{r/2}}
\]
to $S_r(P)$. All other contributions are nonnegative, so
\eqref{eq:skeleta-bounds} gives equality.

For example, let $P=\{x:x_1,\dots,x_k\le0\}$ with just these $k$
constraints. Then $K_P$ is a $k$-simplex of volume $1/k!$ and
$S_k(P)=(2\pi)^{-k/2}$. For $k=1$ this example also has $S_1(P)=\E M_+$.

If $P$ has interior, opposite normals cannot both be
active at the same point. Distinct unit normals of rank one on a face
then consist of a single normal, so each facet has weight one.
The remaining boundary strata lie in finitely many affine spaces of
dimension at most $d-2$ and are $\cH^{d-1}$-null.
The cube calculation below proves the order assertion.
\end{proof}

\subsection{Gaussian layers}

We recover Theorem~1 of Chernozhukov and Koike (2026), cited in
Section~\ref{sec:related}.

\begin{corollary}[Density of the maximum]\label{cor:density}
For every $b\in\R^p$ and $t<t'$,
\[
\P\Bigl(t<\max_{j\le p}\bigl(\langle u_j,G\rangle-b_j\bigr)\le t'\Bigr)\le(t'-t)\,\E M_+.
\]
\end{corollary}

\begin{proof}
Let $F(x)=\max_j(\langle u_j,x\rangle-b_j)$. Ties between two indices lie in finitely many hyperplanes, since the $u_j$ are distinct. Hence $F$ is Lipschitz with $\abs{\nabla F}=1$ almost everywhere. By the coarea formula \citep{EG},
\[
\P(t<F(G)\le t')=\int_t^{t'}\int_{\{F=\tau\}}\varphi\,d\cH^{d-1}\,d\tau.
\]
For $\tau>\inf F$, $\{F\le\tau\}$ is a polyhedron with thresholds $b_j+\tau$ and nonempty interior. Its boundary is $\{F=\tau\}$. For $\tau<\inf F$ the level set is empty. Thus the inner integral is zero or, by Theorem~\ref{thm:skeleta}, at most $\E M_+$, except possibly at a finite minimum level. Integrating gives the claim.
\end{proof}

In the notation of Chernozhukov and Koike (2026, (2.2)),
$h=t'-t$ and $W_+(U)=\E M_+$. Taking the minimum with one gives
their stated bound. For rectangles the normals come in opposite
pairs (Chernozhukov et al., 2026, v2, Appendix~C.1, pp.~72--73).

\subsection{Angle weights in codimension two}\label{sec:angle}
For a regular $p$-gon of inradius $r>0$ centred at zero the vertex
density is $a_p=(2\pi)^{-1}\exp(-r^2/(2\cos^2(\pi/p)))$. The unweighted
sum $p a_p$ grows linearly for fixed $r$, whereas
$S_2(P)=p\sin(2\pi/p)a_p\le1$.

In general position a codimension-two face with normal angle $\theta$
has weight $\sin\theta$. Write $\rho$ for its integral of $\varphi$
against $\cH^{d-2}$. Earlier estimates for ridges use related weights.
\citet{FKLZ} (preprint v1, (5.14)--(5.19) and Lemma~6.3)
use disjoint outward regions and an inverse-angle comparison to control
paired boundary terms. Gao and Zhang (2026, \href{https://arxiv.org/abs/2608.30221v1}{arXiv:2608.30221v1},
Definition~1 and Lemmas~28--30)
work with an irredundant full-dimensional representation. If $z$ is
the projection of a ridge onto its normal plane and $q$ is the Gaussian
mass of its outward normal region, their Lemmas~28 and~29 give
$\sin(\theta/2)\rho\le C(1+\abs z)^2q$. This already implies the
logarithmic order for the sine weight. For
$\abs z\le\sqrt{8\log(2p)}$ sum using $\sin\theta\le2\sin(\theta/2)$
and $\sum q\le1$. Beyond this cutoff use
$\rho\le(2\pi)^{-1}e^{-\abs z^2/2}$ and at most $\binom p2$ ridges.
Their Lemma~30 bounds a different sum with a threshold-dependent weight.

Chernozhukov et al. (2026, v2, Appendix~H, p.~126) integrate over sectors
in the normal planes, with a squared weight. Their earlier
\href{https://arxiv.org/abs/2611.21474v1}{v1 supplement}
(Lemma~H.1, pp.~S12--S14) treats truncated cones through codimension
three. He and Cheng (2026,
\href{https://arxiv.org/abs/2612.19649v1}{arXiv:2612.19649v1},
(7.30)--(7.35)) bound the sum with weights $\theta$ for almost every
threshold vector in their argument, retaining a boundary-layer indicator.
Bounding the indicator by one in the upper estimate and using
$\sin\theta\le\theta$ also gives the order $O(\log(p+1))$.
The bound $S_2(P)\le V_2(K_P)/\pi$ follows instead from the face mass
formula. It has an explicit constant determined by the normals and
applies without a general position assumption.

\subsection{Sharp order for fixed codimension}

\begin{proposition}[Cubes]\label{prop:cube}
Let $P=[-b,b]^d$ with $b>0$, so that $p=2d$, and let $Q(b)=\P(G_1>b)$. Then $P$ is in general position and
\[
S_k(P)=\binom dk\bigl(2\phi(b)\bigr)^k\bigl(1-2Q(b)\bigr)^{d-k},\qquad1\le k\le d,
\]
where $\phi$ is the one-dimensional density. Fix an integer $k\ge1$ and let $b=b_d$ be the unique positive solution of $2d\phi(b)=kb$. Then, as $d\to\infty$, $b_d^2/(2\log d)\to1$ and $S_k(P)/b_d^k\to(k/e)^k/k!$. In particular $S_k(P)\ge c_k(\log p)^{k/2}$ for this choice of $b$ and all large $d$.
\end{proposition}

\begin{proof}
Index the constraints by their normals. Then $F_J$ is nonempty exactly when $J$ contains no pair $\{e_i,-e_i\}$. For $\abs J=k$ there are $\binom dk2^k$ such $J$, all with $\Delta_J=1$ and $\int_{F_J}\varphi\,d\cH^{d-k}=\phi(b)^k(1-2Q(b))^{d-k}$. This gives the formula. The function $b\mapsto2d\phi(b)/b$ decreases from $\infty$ to $0$ on $(0,\infty)$, so $b_d$ exists and is unique. The equation forces $b_d\to\infty$, since $2\phi(b_d)/b_d=k/d\to0$. Taking logarithms gives $b_d^2=2\log d-2\log b_d+O(1)$, first implying $b_d^2=O(\log d)$ and then $b_d^2/(2\log d)\to1$. By the Mills ratio, $Q(b)=(\phi(b)/b)(1+O(b^{-2}))$, so $dQ(b_d)\to k/2$ and $(1-2Q(b_d))^{d-k}\to e^{-k}$. Finally $\binom dk(2\phi(b_d))^k=\binom dk(kb_d/d)^k\sim(kb_d)^k/k!$.
\end{proof}

For the cube, $\E M_+=\E\max_i\abs{G_i}\sim\sqrt{2\log d}$, so $S_k(P)/(\E M_+)^k\to(k/e)^k/k!$. For the upper bound on the expectation use the maximum estimate in the proof of Theorem~\ref{thm:skeleta} with $p=2d$. For $0<\varepsilon<1$ and
$s=(1-\varepsilon)\sqrt{2\log d}$ the Mills ratio gives $dQ(s)\to\infty$,
so $\P(\max_i\abs{G_i}\le s)=(1-2Q(s))^d\to0$. This gives the matching
lower bound on letting $\varepsilon\downarrow0$.

\section{An alternative proof for generating functions}\label{sec:prox}

Summing \eqref{eq:moments} with weights $\lambda^k$ bounds the
generating function of the Gaussian averages by the Wills functional.
We give a direct proof using the proximal map. In the Gaussian
normalization, the Wills functional of $tK$ for $t\ge0$ is
\[
 \Wi_K(t)=(2\pi)^{-d/2}\int_{\R^d}e^{-\dist(y,tK)^2/2}\,dy
 =\E\exp\left(\max_{z\in K}
      \left\{t\langle z,G\rangle-\tfrac12 t^2\abs z^2\right\}\right)
 .
\]
The second representation follows by expanding the square. The
integral representation goes back to \citet{Hadwiger} and is
studied in the Gaussian setting by \citet{Vitale}. By the ordinary Steiner formula,
\begin{equation}\label{eq:wills}
 \Wi_K(t)=\sum_{j=0}^d\frac{t^jV_j(K)}{(2\pi)^{j/2}}
 \le e^{t w(K)}.
\end{equation}
Indeed, the distribution of distance to $tK$ under Lebesgue measure
has mass $\vol_d(tK)$ at zero and density
$\frac{d}{dr}\vol_d(tK+rB^d)$ for $r>0$. Use \eqref{eq:width} and
$n\kappa_n\int_0^\infty r^{n-1}e^{-r^2/2}\,dr=(2\pi)^{n/2}$
for $n\ge1$ to get the polynomial.
To check its linear coefficient, put $R=\max_{z\in K}\abs z$.
The exponent in the expectation lies between
$t h_K(G)-t^2R^2/2$ and $t h_K(G)$. For $0<t\le1$ the absolute
difference quotient of the exponential at zero is bounded by
$(R\abs G+R^2/2)\exp(R\abs G+R^2/2)$, which is integrable.
Differentiation at zero thus gives $V_1(K)/\sqrt{2\pi}=\E h_K(G)$.
The inequality in \eqref{eq:wills} follows from \eqref{eq:mcmullen}.

\begin{proposition}[Proximal comparison]\label{prop:prox}
Under the assumptions of Theorem~\ref{thm:moments}, for $\lambda>0$,
\begin{equation}\label{eq:prox}
 \sum_{j=0}^d\lambda^j\int\varphi_\sigma(x-x_0)\,\Psi_j(f,dx)
 \le\Wi_K(\lambda/\sigma)\le e^{\lambda w(K)/\sigma}.
\end{equation}
For $f=h_K(\cdot-x_0)+c$ the sum equals $\Wi_K(\lambda/\sigma)$.
\end{proposition}

\begin{proof}
For every $y$ there is a unique $x$ such that
$y\in x+\lambda\partial f(x)$. It is the minimizer
\[
 T(y)=\prox_{\lambda f}(y)
 =\operatorname*{arg\,min}_{x\in\R^d}
 \bigl(f(x)+\abs{x-y}^2/(2\lambda)\bigr).
\]
Indeed, the objective is coercive and strictly convex, and the inclusion
is the optimality condition \citep{Moreau,BC}. Monotonicity of the
subgradient gives $\abs{T(y)-T(y')}\le\abs{y-y'}$.
Exhaustion by bounded sets extends \eqref{eq:steiner-measure} to all
Borel sets. For any such $A$, the set in \eqref{eq:steiner-measure} is exactly
$T^{-1}(A)$. Thus $\Phi_\lambda$ is the pushforward of Lebesgue
measure under $T$. Since $y-T(y)\in\lambda K$, the left side of
\eqref{eq:prox} is
\[
 \int_{\R^d}\varphi_\sigma(T(y)-x_0)\,dy
 \le\int_{\R^d}\max_{z\in K}\varphi_\sigma(y-x_0-\lambda z)\,dy
 =\Wi_K(\lambda/\sigma).
\]
The last equality follows by translation and scaling. For the asserted
equality case, write $x=T(y)-x_0$ and $z=(y-T(y))/\lambda$.
Then $z\in\partial h_K(x)$, so $\langle z-u,x\rangle\ge0$ for all
$u\in K$. Hence $\lambda z$ is the nearest point of $\lambda K$ to
$y-x_0$, and equality holds pointwise.
\end{proof}

The integral of the pointwise maximum is the Shtarkov normalizer for
a Gaussian location family \citep{Mourtada}.

\smallskip
\noindent\textit{Remark.} The polynomial inequality in \eqref{eq:prox}
alone cannot justify a termwise comparison. For example,
$2t^2\le t+t^3$ for all $t\ge0$ despite the larger quadratic coefficient
on the left. Section~\ref{sec:radial} compares each order separately.
Summing the resulting face bounds in
Theorem~\ref{thm:skeleta} gives
$1+\sum_{k=1}^d t^k S_k(P)/k!\le\Wi_{K_P}(t)$ for $t\ge0$.

\section*{Statements}

\noindent\textbf{Versions.}
This is the second version. The first appeared on Hexagon on 19 December 2026 as
\href{https://hexagonmath.org/2612.04319v1}{hexagon:2612.04319v1}
under the title \emph{Gaussian averages of Hessian measures and
Nazarov-type bounds for skeleta of polyhedra}.
The present version adds the monotonicity in the scale and the limits at
small and large scales, the deficit estimate at one point
and the equality cases in Theorems~\ref{thm:moments} and~\ref{thm:skeleta}.

\smallskip
\noindent\textbf{Code availability.}
A Lean~4 formalization (version 1.0.0) is archived on Zenodo at \doiurl{10.5281/zenodo.25556716}.
The file \texttt{GaussianHessian/MainResults.lean} states the results
with the numbering of this paper.
Some formal proofs use different arguments.

\smallskip
\noindent\textbf{Competing interests.}
The author declares no conflict of interest.

\section*{AI methodology}
The author used Anthropic's Claude and OpenAI's ChatGPT and Codex at
several stages of this work.
\emph{Literature.} The tools helped search for prior work and relevant
mathematical methods.
\emph{Mathematics.} They contributed to the development of arguments and
proofs. In particular, they drafted the deficit estimate
(Proposition~\ref{prop:deficit}), the scale limits and the equality cases in
Theorem~\ref{thm:moments}, and the equality cases in Theorem~\ref{thm:skeleta}.
\emph{Formal verification.} They wrote substantial parts of the Lean code.
\emph{Writing.} They generated substantial portions of earlier drafts and
assisted with revision and language editing.
The author led the research, has read and understood the entire manuscript
and verified its claims. The author takes responsibility for independently
checking the literature and for the originality, accuracy and integrity of
the work.

\end{document}